\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs,mathtools,microtype}
\usepackage[textwidth=154mm,textheight=239mm,centering,headheight=14pt]{geometry}
\usepackage{booktabs,array,tabularx,enumitem,graphicx,tikz,needspace}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{183F66}
\definecolor{sea}{HTML}{076A63}
\definecolor{oxide}{HTML}{A83A14}
\definecolor{wash}{HTML}{E8F2F1}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=ink,pdfauthor={Eren Ercan},bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{question}[theorem]{Question}
\newcommand{\guide}[1]{\medskip\par\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}Xr@{}}
\toprule \textbf{Hypotheses}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
#1\bottomrule\end{tabularx}\end{minipage}\par\medskip}
\setlist{leftmargin=1.7em}
\microtypesetup{expansion=false}
\hypersetup{pdftitle={Rees valuations and Bernstein--Sato multiplicities on normalized blowups}}
\title[Rees valuations and Bernstein--Sato multiplicities]{Rees valuations and Bernstein--Sato multiplicities on normalized blowups}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\subjclass[2020]{Primary 14F10, 32S40; Secondary 13A30, 11S40}
\keywords{Bernstein--Sato polynomial, Rees valuation, normalized blowup, local integrability, pole order}
\begin{document}
\begin{abstract}
For a nonzero proper ideal on a smooth complex germ, every point of the normalized blowup above the germ gives a Bernstein root from its local integrability threshold. Its multiplicity is at least the largest number of critical divisors meeting over that point. More generally the Bernstein polynomial detects the full order of each pole of local complex periods throughout the unit interval beyond the local threshold. This gives the Rees-divisor root asked for by Howald, Musta\c{t}\u{a} and Yuen, together with all shifts from the valuation semigroup below the ideal order. We compute the eventual degree of the common factor from all Rees progressions. We prove strong monodromy with multiplicities for toroidal normalized blowups with compatible volume boundary. For every ideal a single auxiliary factor gives this conclusion for all its powers times that factor and throughout each resulting integral-closure class.
\end{abstract}
\maketitle
\tableofcontents
\guide{
Any normalized blowup & A local threshold gives a root with the multiplicity forced by critical crossings. & \hyperref[band]{\S\ref*{band}}\\
A Rees divisor of order $N$ & All realized shifts $0\le\gamma<N$ give roots. & \hyperref[rees]{\S\ref*{rees}}\\
A fixed weighted period & A pole at $-\rho$ gives its full order at $-\rho/k$ for $k>\rho-c_y$. & \hyperref[powers]{\S\ref*{powers}}\\
Finitely many ideals & One auxiliary ideal works for all products of powers simultaneously. & \hyperref[cofinal]{\S\ref*{cofinal}}\\
Toroidal boundary & Pole order bounds for the topological and split arithmetic zeta functions. & \hyperref[tor]{\S\ref*{tor}}\\
}
\section{The local threshold and the Bernstein polynomial}
Let $I=(f_0,\ldots,f_m)$ be a nonzero proper ideal on a smooth complex germ $(X,x)$, and let $b_{I,x}$ be its Bernstein--Sato polynomial in the convention of Budur, Musta\c{t}\u{a} and Saito \cite{BMS}. On a log resolution factoring through the normalized blowup write
\[
\widetilde Y \xrightarrow{p}Y=\operatorname{Nor}(\operatorname{Bl}_I X)
  \xrightarrow{\eta} X,\quad \pi=\eta p,\qquad
 I\mathcal O_{\widetilde Y}=\mathcal O_{\widetilde Y}(-\textstyle\sum N_E E),
 \quad K_{\widetilde Y/X}=\textstyle\sum(\nu_E-1)E.
\]
For $y\in\eta^{-1}(x)$ take the minimum ratio $c_y=\min_{y\in p(E),\,N_E>0}\nu_E/N_E$. Let $r_y$ be the greatest number of divisors attaining this minimum that have a common point in $p^{-1}(y)$.
\begin{theorem}\label{main}
For every such $y$, $(s+c_y)^{r_y}$ divides $b_{I,x}(s)$. The normalized blowup may be singular and $p^{-1}(y)$ may have positive dimension.
\end{theorem}
At a general point of a Rees divisor $E$ only one component contributes. Using a holomorphic section as a weight gives the following strengthening of the root assertion in \cite[Remark 4.2]{HMY}.
\begin{corollary}\label{Rees}
Let $E$ be a prime divisor of the normalized blowup with $N_E>0$ whose centre contains $x$. For every nonzero holomorphic germ $h$ with $\gamma=v_E(h)<N_E$,
\[
                     s+\frac{\nu_E+\gamma}{N_E}\ \mid\ b_{I,x}(s).
\]
\end{corollary}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm,>=Latex]
\fill[wash] (0,0) ellipse (2.1 and 1.14);
\draw[sea,thick] (-1.65,-.66)--(1.65,.66) node[right] {$E_1$};
\draw[sea,thick] (-1.55,.76)--(1.55,-.76) node[right] {$E_2$};
\fill[oxide] (0,0) circle(2.7pt);
\node at (0,-.82) {$p^{-1}(y)$};
\draw[->,ink,thick] (2.52,0)--(3.65,0) node[midway,above] {$p$};
\fill[wash] (4.64,0) ellipse (.77 and .64);
\fill[oxide] (4.64,0) circle(2.7pt) node[below] {$y$};
\node at (4.64,.95) {$R_y<\varepsilon$};
\draw[->,ink,thick] (5.7,0)--(6.65,0);
\node[align=left,anchor=west] at (6.7,0) {$\nu_1/N_1=\nu_2/N_2=c_y$\\[5pt]
$\displaystyle\int_0^\delta u_i^{2N_i\tau}\frac{du_i}{u_i}\sim\frac1{2N_i\tau}$\\[6pt]
\textcolor{oxide}{$(s+c_y)^2\mid b_{I,x}(s)$}};
\end{tikzpicture}
\caption{Two critical components meet above $y$. Each radial integral contributes a pole in $\tau=s+c_y$. Positivity preserves their product. Two disjoint components of the same ratio alone would give no such conclusion.}
\end{figure}
Budur, Musta\c{t}\u{a} and Saito \cite[Theorem 2]{BMS} obtain
roots from jumping coefficients in the first unit interval above
the log canonical threshold. For a single regular function, Budur,
Shi and Zuo \cite[Theorems 1.1 and 1.3]{BSZ} detect remarkable numbers
and slopes of retained divisors on the log canonical model.
For other approaches to roots of ideals, Chen and Zuo
\cite{CZ} use differential equations and Shi and Zuo \cite{SZ}
give a combinatorial criterion. Their applications include
determinantal ideals. Our test is local on the normalized blowup
and keeps the lengths of the principal parts. For principal ideals,
Chen, Shi and Zuo \cite{CSZ} use intersection pairings for
arrangements and Newton nondegenerate polynomials. A polynomial
nondegenerate on its Newton faces need not generate an ideal with
monomial integral closure.

The proof keeps a small neighbourhood of $y$ by introducing a homogeneous test on the graph coordinates. A positive shift then has an extra factor of the ideal generator. Angular integration doubles the radial gain of this one-sided shift.
\section{Local periods on the normalized blowup}

Let \(X\) be a smooth complex germ, let
\(I=(f_0,\ldots,f_m)\subset\mathcal O_X\) be nonzero and proper, and put
\begin{equation*}
\eta:Y=\operatorname{Nor}(\operatorname{Bl}_I X)\longrightarrow X . \tag{1}
\end{equation*}
Fix \(y\in Y\) above \(V(I)\). Work in an ordinary blowup chart
generated by \(f_0\), and retain a finite normalized representative
around \(y\). Its actual coordinate map is
\begin{equation*}
\theta=(x_1,\ldots,x_n,f_1/f_0,\ldots,f_m/f_0). \tag{2}
\end{equation*}
The map to its image is finite. Separate the finitely many points of
the fibre of \(\theta(y)\), and use the component containing \(y\).
For a small positive regular value \(\varepsilon\), write
\begin{equation*}
R_y=\|\theta-\theta(y)\|^2,\qquad U_\varepsilon=\{R_y<\varepsilon\}. \tag{3}
\end{equation*}
These are chart caps; their compact closures shrink to \(y\).

Choose a nowhere-zero holomorphic source volume \(dx\) on \(X\).
On the dense open set where (1) is an isomorphism, its positive volume
defines a measure on \(Y\). Its extension is the positive measure
obtained by pushing forward \(|\pi^*dx|^2\) from any resolution
\(\pi:\widetilde Y\to X\) factoring through \(Y\). The usual
change-of-variables theorem shows that this measure, denoted
\(\mu_X\), is independent of the resolution. Sets supported on the
exceptional locus have measure zero.

Fix a real number \(\alpha<0\). Initially for \({\rm Re}\,s\) large,
set
\begin{equation*}
J_{y,\varepsilon,\alpha}(s)=
  \int_{U_\varepsilon}|f_0|^{2s}
                    (\varepsilon-R_y)^{-\alpha}\,d\mu_X . \tag{4}
\end{equation*}
One may use a positive Hermitian form in (3). A different nonvanishing
volume or local generator of \(I\mathcal O_Y\) multiplies the integrand
by a positive analytic unit at real \(s\).

\noindent\textbf{Definition.} The number \(c_y\) is the germwise integrability
threshold of \(|f_0|^{-2c}d\mu_X\) at \(y\). The number \(r_y\) is the
order of the first pole, at \(s=-c_y\), in (4), for all sufficiently
small regular caps. Equivalently, it is the unique positive integer
for which
\begin{equation*}
\lim_{\tau\downarrow0}\tau^{r_y}
             J_{y,\varepsilon,\alpha}(-c_y+\tau)
                         \ \text{exists and lies in }(0,\infty). \tag{5}
\end{equation*}
The proposition below proves existence, stabilization and independence
in this definition. Thus these quantities refer to the positive
pushed-forward measure, rather than to an arbitrarily selected
exceptional divisor.

\section{A resolution formula for the order}

Take a log resolution \(p:\widetilde Y\to Y\) with composite
\(\pi=\eta p\), chosen to be an isomorphism off \(V(I)\). Write
\begin{equation*}
I\mathcal O_{\widetilde Y}
      =\mathcal O_{\widetilde Y}\Bigl(-\sum_E N_EE\Bigr),
 \qquad
 K_{\widetilde Y/X}=\sum_E(\nu_E-1)E. \tag{6}
\end{equation*}
Include all strict and exceptional components needed for an SNC
divisor. Components with \(N_E=0\) are harmless for the minimum below.
There are finitely many relevant components after restricting to a
relatively compact representative above the chosen cap.

\begin{proposition} One has
\begin{equation*}
c_y=\min_{E:\ y\in p(E),\ N_E>0}\frac{\nu_E}{N_E}, \tag{7}
\end{equation*}
and
\begin{equation*}
r_y=\max\left\{|A|:
  y\in p\!\left(\bigcap_{E\in A}E\right),\
  \nu_E=c_yN_E\ \text{for every }E\in A
                    \right\}. \tag{8}
\end{equation*}
The empty intersection is not used. These formulas are independent of
the chosen log resolution. In particular \(c_y>0\) and \(r_y\ge1\).

\end{proposition}
\begin{proof} Properness makes every image in (7) and (8) closed.
After shrinking the cap, any component or intersection whose image
does not contain \(y\) is absent. Therefore the relevant minimum and
maximum are the same in every sufficiently small cap.

In an SNC chart on \(\widetilde Y\), the pullback of (4) is a finite
sum of integrals of the form
\begin{equation*}
\int
    \prod_{i=1}^a|t_i|^{2(N_i s+\nu_i-1)}
    A(t,z;s)\,(\varepsilon-R_y(t,z))^{-\alpha}\,dV_{t,z}, \tag{9}
\end{equation*}
where the coefficient \(A\) is nonnegative for real \(s\), is smooth,
and is strictly positive on a smaller chart wherever the original
volume and the partition coefficient do not vanish. Units in \(f_0\)
are included in \(A\). A nonnegative partition of unity may be used
for this integrability computation.

The elementary one-variable condition is \(N_i{\rm Re}\,s+\nu_i>0\).
It proves (7). At \(s=-c_y+\tau\), every exponent
\(\nu_i-c_yN_i\) is nonnegative. An index is critical precisely when
this exponent is zero. Repeated one-variable Mellin expansion gives
one factor \(1/(2N_i\tau)\) from each critical radial coordinate.
The angular integral contributes \(2\pi\) in the corresponding
coordinate. Noncritical coordinates are integrable at \(\tau=0\).
Consequently the maximal possible order is (8).

An intersection attaining (8) has a relatively open piece on which
the remaining coefficient is positive. Its contribution to the
coefficient of \(\tau^{-r_y}\) is positive. Every other chart has
nonnegative leading coefficient. Thus cancellation is impossible and
(5) follows. The cap boundary causes no singularity in this initial
calculation because \(\alpha<0\). Formula (9) also gives a
meromorphic continuation in \(s\) and in \(\alpha\), by the usual SNC
Mellin continuation at the transverse cap boundary.

Integrability and the positive pole order in (4) are intrinsic under
proper change of variables. This proves resolution independence.
Positive analytic changes of volume, ideal trivialization and cap
metric preserve the threshold and the positivity of the leading
coefficient. The stabilization already proved using proper images
shows that the same pair \((c_y,r_y)\) occurs for every sufficiently
small regular actual cap. \end{proof}

\section{The graph quotient and a localizing factor}

Use the original graph and its full BMS unit quotient
\begin{equation*}
\begin{gathered}\mathcal B_f=\mathcal O_X[\partial_t]\delta_f,\qquad
 N_I=V^0\mathcal D_{X,t}\delta_f,\qquad
 N_I^+=V^1\mathcal D_{X,t}\delta_f,\\
 Q_I=N_I/N_I^+,
 \qquad S_I=-\sum_i\partial_{t_i}t_i . \end{gathered}\tag{10}
\end{equation*}
The scalar annihilator of \([\delta_f]\) is \(b_I(S_I)\).
The source is not replaced by its localization on the resolution.

Write $u_i=\partial_{t_i}$ on the polynomial model of this graph.
For $\ell=0,1$ the two lattices in (10) are
\begin{equation*}
 V^\ell\mathcal D\,\delta_f=
 \mathcal D_X\sum_{\beta} I^{|\beta|+\ell}u^\beta\delta_f .
 \tag{11}
\end{equation*}
Indeed, order a monomial with the normal derivatives to the left of
the values $t_i$ and with the source operators outside. Then
$\partial_t^\beta t^\lambda\delta_f=f^\lambda u^\beta\delta_f$,
and the filtration requires $|\lambda|\ge|\beta|+\ell$.
Commuting a derivative past a value preserves this difference.
For analytic coefficients one first takes out the required number
of values and then restricts the remaining coefficient to the graph.

Use coordinates with $dx=dx_1\wedge\cdots\wedge dx_n$ and write
$w=t_{>0}/t_0$. Let $\Phi(x,w)$ be smooth, with compact support in
the ordinary chart, allowing dependence on the conjugate variables.
Work over the one sheet neighbourhood chosen in Section 2, which
can itself have several sheets over nearby ordinary chart points.
For now the support is strictly inside the chosen neighbourhood in
the base of the finite map. Consider
\begin{equation*}
 \Psi_s(x,t)=|t_0|^{2s}\Phi(x,w),\qquad
 \mathcal L_s(h u^\beta\delta_f;\Phi)=
 (-1)^{|\beta|}\int h(x)
    (\partial_t^\beta\Psi_s)(x,f(x))\,|dx|^2 .
 \tag{12}
\end{equation*}
The integral uses $f_0\ne0$ on the selected part of the chart.
All differentiations are Wirtinger differentiations, so the conjugate
coordinates remain fixed. Initially $\Re s$ is sufficiently large
for the given finite list of terms. This is the diagonal pairing with
the conjugate coefficient copy.

The transpose of $S_I$ on tests is $\sum_i t_i\partial_{t_i}$.
It kills every ratio and acts by $s$ on $|t_0|^{2s}$. Hence
\begin{equation*}
 \mathcal L_s(S_I v;\Phi)=s\mathcal L_s(v;\Phi).
 \tag{13}
\end{equation*}
Indeed, multiplication by $t_i$ on a graph element transposes to
multiplication on the test, by the product rule in (12).
At fixed $t$, a source derivative transposes to minus the explicit
$x$ derivative on $\Phi$. To see this, use
\begin{equation*}
 \partial_{x_j}(h u^\beta\delta_f)
   =h_{x_j}u^\beta\delta_f-
        \sum_i h(f_i)_{x_j}u^{\beta+e_i}\delta_f .
 \tag{14}
\end{equation*}
The two terms integrate to the total derivative of the evaluated
product minus its explicit test derivative. The conjugate graph
contributes no $x_j$ derivative. Thus
\begin{equation*}
 \mathcal L_s(\partial_{x_j}v;\Phi)
       =-\mathcal L_s(v;\partial_{x_j}\Phi).
 \tag{15}
\end{equation*}

\section{Proper fibres and the integration by parts}

Here are the support and convergence details of (15).
The finite chart map over a sufficiently small ball separates
the preimages of its centre into disjoint neighbourhoods, proper over
that ball. Over $f_0\ne0$ the selected part is open and closed in the
inverse image of the ball. Consequently, after a smooth cutoff
removing $|f_0|<\delta$, the integrand extends by zero to a compactly
supported smooth function on the original source. A derivative of
this cutoff costs at most $O(\delta^{-1})$ on
$\delta\le |f_0|\le 2\delta$. On the support of the test the ratios
are bounded, and direct differentiation gives
\begin{equation*}
 \partial_t^\beta\Psi_s=
 |t_0|^{2s}t_0^{-|\beta|}D_{\beta,s}\Phi,\qquad
 D_{\beta,s}\Phi\ \text{smooth in }(x,w).
 \tag{16}
\end{equation*}
The operator is polynomial in $s$. At order $j$, the next operation
is $\partial_{w_i}$ for $i>0$, or
$s-j-\sum_i w_i\partial_{w_i}$ for $i=0$.
The cutoff term therefore tends to zero for $\Re s$ large, even
after any fixed finite number of transfers. This proves (15).
Properness of $p$ gives compact support on the resolution over the
selected chart, including the entire fibre of $y$.

By (11) and (15) it remains to treat terms
\begin{equation*}
 h f^\lambda u^\beta\delta_f,\qquad
                 q'=|\lambda|-|\beta|\ge\ell.
 \tag{17}
\end{equation*}
Each such pairing, after transfer, is a finite sum of integrals of
\begin{equation*}
             |f_0|^{2s} f_0^{q'} B(x,f_{>0}/f_0;s)\,|dx|^2 ,
 \tag{18}
\end{equation*}
where $B$ is smooth and entire in $s$. This retains all mixed
normal derivatives and allows arbitrary holomorphic source weights.
A general nonvanishing volume is handled by including its smooth
density in the test.

The original cap weight fits this calculation. Put
$C=\varepsilon-\|(x,w)-\theta(y)\|^2$. Use $\Phi=C_+^{-\alpha}$
times a cutoff identically one on the closed cap, with
$C_+=\max(C,0)$. Initially choose $\Re\alpha$ sufficiently negative
for the finitely many derivatives under consideration. Formula (18)
then has the additional factors $C_+^{-\alpha-j}$ with $j$ a
nonnegative integer. We continue these factors as distributions in
the real coordinate $C$ near the cap face. This face is transverse
to each resolved stratum by our choice of $\varepsilon$.
In particular all the normal complex coordinates can be retained
when one real tangential coordinate is changed to $C$.
This diagonal integration by parts supplies the Green identity even
at a parameter where a regularized circle has trivial monodromy.

\section{A full unit interval of poles}\label{band}
We now allow the integrand in (4) to be multiplied by a holomorphic section $a$ of the original source and a holomorphic coefficient on the conjugate copy. In particular we allow the weight $|a|^2$. Take $\alpha<0$. We also permit an arbitrary smooth test $\Phi$ as in (12), supported in a sufficiently small chart cap.
\begin{theorem}\label{bandthm}
If the resulting period has a pole of order $r$ at $s=-\rho$, with $0<\rho<c_y+1$, then $(s+\rho)^r$ divides $b_{I,x}(s)$.
\end{theorem}
\begin{proof}
In (18) a positive word has $q'\ge1$. Its absolute radial gain alone would only give half the required interval. The angular variables impose the other half.
In a resolved chart use, for normal coordinates $t_i$ on the resolution,
\begin{equation*}
 t_i=u_i/v_i,\qquad \overline t_i=u_iv_i,\qquad
                  u_i>0,\quad |v_i|=1 .
 \tag{19}
\end{equation*}
These $t_i$ are local parameters on the resolution and are
independent of the earlier graph notation. Absorb nonvanishing units,
the partition of unity and any smooth density into the coefficient.
At the cap face use the tangential change just described, so the
one-dimensional distribution $C_+^{-\alpha-j}$ is independent of
the normal variables. Its pairing with a compactly supported smooth
coefficient is smooth in the remaining variables, meromorphic in
$\alpha$ and has possible poles only at integral $\alpha$.
A Taylor monomial $t^m\overline t^{m'}$ has angular character
\begin{equation*}
 \prod_i v_i^{m'_i-m_i-q'N_i}.
 \tag{20}
\end{equation*}
Consequently the full angular average keeps exactly
\begin{equation*}
 m'_i=m_i+q'N_i.
 \tag{21}
\end{equation*}
Including the original volume, its radial factor is
\begin{equation*}
 \prod_i u_i^{\,2(\nu_i+N_i s+m'_i)}\,\frac{du_i}{u_i}.
 \tag{22}
\end{equation*}
For smooth coefficients expand in each normal coordinate to any
finite order $L$ with a radial cutoff near zero. In the product of
Taylor and remainder operators every remainder has a gain of
$L+1$ in its own variable, simultaneously by the integral remainder
formula. Take $L$ large on a prescribed compact $s$-set. The Taylor
variables then give (21) and the remainder variables are absolutely
integrable. This also proves the meromorphic continuation of (12).

For a positive term $q'\ge1$ and hence $m'_i\ge N_i$. At $s=-\rho$,
\begin{equation*}
 \nu_i-\rho N_i+m'_i\ge(c_y+1-\rho)N_i>0\qquad(N_i>0).
 \tag{23}
\end{equation*}
The $N_i=0$ variables are harmless. This proves holomorphy for all
nonintegral $\alpha$ and smooth tests. At a negative integral
$\alpha$, take the constant Laurent coefficient in $\alpha$ in the
identity pairing $b_I(S_I)\delta_f$ with the test. On the left
the undifferentiated cap distribution is regular in $\alpha$. On
the right each Laurent coefficient remains holomorphic throughout
the indicated $s$-band by (23), since the possible $\alpha$ factors
in the tangential pairing are independent of $s$. The same argument
defines the pairing on the whole quotient by taking constant terms.
In particular there is no excluded negative cap exponent.

\smallskip\noindent\textit{Principal parts.}

The full principal-part map at \(s=-\rho\), formed before separating
any intersecting denominator factors, intertwines \(S_I\) with
multiplication by \(s\). The preceding calculation shows that it annihilates
\(N_I^+\), so it factors through the quotient \(Q_I\).
If the image of a specified section has a pole of exact order \(r\),
its cyclic principal-part module has length \(r\) over
\(\mathbb C\{s+\rho\}\). Since \(b_I(S_I)\) annihilates \(Q_I\),
it annihilates that cyclic module, proving the theorem.

For the weight $|a|^2$, \(S_I\) commutes with multiplication by \(a\), and
\(b_I(S_I)a\delta_f=a\,b_I(S_I)\delta_f\in N_I^+\).
The conjugate section is a coefficient for the relative source.
Thus the entire original unit relation acts on the weighted period.
This proof includes all integer values of \(\rho\) in the open band.
It uses no scalarization Gamma factor.

\end{proof}
The unweighted period has order $r_y$ at $-c_y$ by (5)--(8), proving Theorem~\ref{main}. The order is a lower bound on Bernstein multiplicity. The theorem concerns these complex periods, and does not identify an arbitrary zeta residue with such a period.

\section{Rees divisors and common factors}\label{rees}
\begin{proof}[Proof of Corollary~\ref{Rees}]
Take a general smooth point on $E$, away from the other components and the zeros of the leading coefficient of $h$. The normalized blowup is regular there. Its local threshold is $\nu_E/N_E$, and the first pole after weighting by $|h|^2$ is at $-(\nu_E+\gamma)/N_E$. This value belongs to the open interval of Theorem~\ref{bandthm} precisely when $\gamma<N_E$. For a positive-dimensional centre the general point may be chosen over any sufficiently small neighbourhood of $x$. A Bernstein relation at $x$ holds throughout such a neighbourhood, giving the asserted stalk.
\end{proof}
Suppose \(J\) is any ideal with \(\overline J=\overline I\).
Their normalized Rees algebras agree, since
\(\overline{I^k}=\overline{J^k}\) for every \(k\). Thus their normalized
blowups agree, as do their invertible ideal divisors there. The
pushed-forward source-volume measure is the same. The intrinsic
numbers \(c_y,r_y\) consequently agree for \(I\) and \(J\).
Applying the entire threshold theorem separately to the actual
generators of \(J\) proves
\begin{equation*}
\prod_{\rho}
    (s+\rho)^{\,\max\{r_y:c_y=\rho,\ \eta(y)\ {\rm near}\ x\}}
                         \ \mid\ b_{J,x}(s). \tag{24}
\end{equation*}
The product uses the finitely many distinct values occurring in (7),
and a factor with empty indexing set is omitted. This is a common
Bernstein factor for the whole integral-closure class. It does not
assert equality of their full Bernstein polynomials.

More generally, if \(\overline J=\overline{I^k}\), \(k\ge1\), the
normalized blowup remains the same and its divisor is multiplied by
\(k\). Formula (7) gives \(c_y(J)=c_y(I)/k\), while (8) gives
\(r_y(J)=r_y(I)\). Hence the factor in (24), with each \(\rho\)
replaced by \(\rho/k\), divides \(b_{J,x}(s)\). The argument uses
the normalized blowup and actual graph source; it does not
select a root from a shifted scalar power factorization.

\section{Powers and root progressions}\label{powers}
For a function $f$, L\H{o}rincz and Yang \cite[Corollary 1.9]{LY}
compute a monodromy nilpotency index from root multiplicities of
$b_{f^k}$. Here we use the generators of the ideal power $I^k$.
Taking the $k$th power of a single linear combination of the
generators would give a different graph.
\begin{proposition}
Suppose a specified period as in Theorem~\ref{bandthm} has a pole of order $r$ at $-\rho$, possibly outside the first interval. For every integer $k\ge1$ with $k>\rho-c_y$ one has $(s+\rho/k)^r\mid b_{I^k,x}(s)$.
\end{proposition}
\begin{proof}
The blowup and its normalization are unchanged under passage to powers. In the $f_0^k$ chart the products $f_0^{k-1}f_i$ recover each old ratio, and all other product ratios are polynomials in these. We may use the same cap, with the redundant ratios omitted. Its period becomes $J(ks)$, and its threshold is $c_y/k$. Apply Theorem~\ref{bandthm} using $\rho/k<c_y/k+1$.
For sharpness let $f=x_1\cdots x_r$, $I=(f)$, $a=f^m$, $m\ge1$. At the crossing $c_y=1$ and $\rho=m+1$ has order $r$. But $b_{I^k}(s)=\prod_{j=1}^k(s+j/k)^r$, so $k=m$ is insufficient.
\end{proof}
For a Rees divisor $E$ write $\Gamma_E=\{v_E(h):0\ne h\in\mathcal O_{X,x}\}$.
\begin{proposition} The semigroup \(\Gamma_E\) above is numerical. Let \(c_E\) be its conductor and \(g_E=|\mathbb N\setminus\Gamma_E|\). For every \(k\ge1\) and every ideal $J$ with \(\overline J=\overline{I^k}\),

\begin{equation*}
\prod_{\gamma\in\Gamma_E\cap[0,kN_E)}
\left(s+\frac{\nu_E+\gamma}{kN_E}\right)\mid b_{J,x}(s). \tag{25}
\end{equation*}

If \(kN_E\ge c_E\), then

\begin{equation*}
\deg b_{J,x}\ge kN_E-g_E,
\qquad
\prod_{j=c_E}^{kN_E-1}
\left(s+\frac{\nu_E+j}{kN_E}\right)\mid b_{J,x}(s). \tag{26}
\end{equation*}

\end{proposition}
\begin{proof} The fraction field of the smooth local ring is the valued function field, and the primitive divisorial valuation has value group \(\mathbb Z\). Therefore the subgroup generated by values of elements of the local ring is \(\mathbb Z\). A finite subset of \(\Gamma_E\) has gcd one. The additive semigroup generated by that subset has finite complement in \(\mathbb N\), so the larger additive semigroup \(\Gamma_E\) does too. The normalized blowups of $I$ and \(I^k\) agree, while the ideal divisor is multiplied by $k$. Every $J$ in the displayed integral-closure class has that same normalized blowup and divisor. Apply Corollary~\ref{Rees} to the generators of $J$. The factors are distinct. Below \(kN_E\) precisely \(g_E\) integers are missing once the conductor is passed.

\end{proof}
Consequently, for every rational \(0<r<1\), \(-r\) is a root of \(b_{J_k,x}\) for every sufficiently large $k$ in the progression \(kN_Er\in\mathbb Z\), uniformly over all \(\overline{J_k}=\overline{I^k}\). Set \(\gamma=kN_Er-\nu_E\), which eventually lies between the conductor and \(kN_E-1\).

There is a stronger union bound. If the distinct Rees values are \(N_1,\ldots,N_t\), inclusion--exclusion on the grids gives

\begin{equation*}
\liminf_{k\to\infty}\frac{\deg b_{J_k,x}}k
\ge
\sum_{\varnothing\ne A\subseteq\{1,\ldots,t\}}
(-1)^{|A|+1}\gcd(N_i:i\in A). \tag{27}
\end{equation*}

Indeed, apart from $O(1)$ semigroup gaps and endpoint corrections, the roots contributed by $E$ have opposite values \(j/(kN_E)\) in \((0,1)\). The intersection of the grids indexed by $A$ is the grid of denominator \(k\gcd(N_i:i\in A)\). This proves (27). 

\begin{theorem}[Exact eventual count]\label{count}
Index \emph{all} Rees divisors by $i$, retaining repeated values of
$N_i$, and let $D_k$ be the least common multiple of the products in
(25). For every nonempty index set $A$ put
\[
 g_A=\gcd_{i\in A}N_i,\qquad m_i=N_i/g_A,\qquad
 h_A=\min_{i\in A}\left\lfloor\frac{\nu_i-1}{m_i}\right\rfloor,
\]
\[
 G_A=\{j\ge1:\ jm_i-\nu_i\notin\Gamma_i\ \text{for some }i\in A\}.
\]
Then for all $k$ with $kg_A+h_A\ge\max(G_A\cup\{0\})$ for every $A$,
\[
 \deg b_{J_k,x}\ \ge\ \deg D_k
   =\sum_{A\ne\varnothing}(-1)^{|A|+1}
             \bigl(kg_A+h_A-|G_A|\bigr).
\]
\end{theorem}
\begin{proof}
The common positive grid for the shifts in $A$ consists of
$j/(kg_A)$, $j\ge1$. Its $i$th shift must be $jm_i-\nu_i$.
The strict upper bound on each shift gives exactly
$j\le kg_A+h_A$. Membership in every semigroup removes precisely the
integers in $G_A$, including those with a negative shift. The
conductors make this set finite. Inclusion--exclusion now counts
the distinct roots, including those at and above one in absolute
value. This computes the degree of the guaranteed squarefree factor.
Further roots and higher multiplicities can occur.
\end{proof}

\section{Toroidal normalized blowups}\label{tor}
For the monomial setting see also \cite{HL}. Suppose $Y$ has a toroidal boundary containing the ideal divisor and the divisor of the pulled-back source volume. On each local cone write $N$ for ideal order and $\nu$ for logarithmic volume order. For $\rho>0$ let $d_\rho$ be the largest dimension of an original cone face $G$ near the fibre on which $\nu=\rho N$, with empty maximum zero.
\begin{theorem}
For rational $\rho>0$ we have $(s+\rho)^{d_\rho}\mid b_{I,x}(s)$. The order of a local topological pole at $-\rho$ is at most $d_\rho$. The same bound holds for poles of real part $-\rho$ in the compatible split good-reduction arithmetic formula. In particular the result applies when the integral closure of $I$ is monomial in smooth coordinates.
\end{theorem}
\begin{proof}
At a general point of the stratum corresponding to $G$ the local cone is $G$. A regular subdivision has all its rays of ratio $\rho$, and a maximal crossing there has $\dim G$ components. Hence $c_y=\rho$ and $r_y=\dim G$. Theorem~\ref{main} gives the factor, using nearby points as in Corollary~\ref{Rees}. It remains to bound the order on the original cones, since exceptional rays of a subdivision could give misleading candidate orders.

In the topological resolution formula, regroup the contributions over each stratum of the original cones. The full-dimensional regular subcones contribute the products of reciprocal ray forms $\nu+sN$ times the Euler characteristic of the stratum. A lower-dimensional subcone over its interior has a positive-dimensional torus factor, of Euler characteristic zero. By additivity the resulting cone factor is the lattice-normalized integral
\[
 I_C(z)=\int_C e^{-\langle z,u\rangle}\,du,\qquad z=\nu+sN.
\]
This computation uses the usual monomial normal coordinates on a regular subdivision. If $z_0=\nu-\rho N$ vanishes on $\operatorname{span} C$, the simplicial denominators bound the order by $\dim C$. Otherwise choose $v$ in that span with $z_0(v)\ne0$. Integrating the divergence of $v e^{-z(u)}$ gives
\[
 z(v)I_C(z)=-\sum_{G\text{ facet}}(v\cdot n_G) I_G(z)
\]
with the fixed measure conversions absorbed in the normals. The identity continues rationally and $z(v)$ is a unit at $s=-\rho$. Induction on the faces proves the bound.

In the split arithmetic formula the valuation strata give lattice sums
\[
 H_P(s)=\sum_{u\in P\cap\mathbb Z^n}q^{-\nu(u)-sN(u)},
\]
where $q$ is the residue cardinality and $P$ is a rational polyhedron with pointed recession cone $C$. Indeed each regular chart has geometric-series factors obtained by summing the integral orders of the normal coordinates. Grouping lattice points in the relative interiors of the subdivision cones counts each valuation once. The split torus factors account for the remaining unit coordinates. Open faces and residue-tube conditions are handled by finite differences of such sums.

Fix $\operatorname{Re}s_0=-\rho$. If $z_0$ does not vanish on $\operatorname{span} C$, choose $v\in\operatorname{relint}(C)$ integral with $z_0(v)\ne0$. Translation gives
\[
 (1-q^{-\nu(v)-sN(v)}) H_P(s)=H_{P\setminus(v+P)}(s).
\]
The factor on the left is a unit at $s_0$ even for nonzero imaginary part. For an integral defining form $L_i$ of $P$, the shell satisfies $b_i\le L_i(u)< b_i+L_i(v)$ for at least one $i$. Only finitely many heights occur. Each such slice has recession a proper face $C\cap\ker L_i$, so inclusion--exclusion reduces the dimension. When $z_0$ vanishes on $\operatorname{span} C$, the quotient by that span is bounded and only finitely many lattice cosets occur. The function $z_0$ is bounded on $P$, and $N$ is positive away from the origin on $C$ since $\nu$ is. Thus $\#\{u\in P\cap\mathbb Z^n:N(u)\le L\}=O(L^{\dim C})$. It follows that $H_P(s_0+t)=O(t^{-\dim C})$ as $t\downarrow0$. Rationality gives the required order bound. This induction uses only original faces.
Finally, normalized blowup and ideal divisor are preserved under integral closure. A monomial ideal gives the normal fan of its Newton polyhedron, with the coordinate boundary and its monomial volume form.
\end{proof}

\section{One auxiliary ideal for simultaneous products}\label{cofinal}
\begin{theorem}
Given finitely many nonzero proper ideals $I_i$ on the germ, set
$K=\prod_i I_i$ and fix $M\ge1$. There are an ideal $B$, an integer
$q$ and a single log resolution $\pi:W\to X$ such that
\[
 K^q\subseteq B\subseteq K^M,\qquad
 \operatorname{Bl}_{B^b\prod_i I_i^{a_i}}X=W
               \qquad(a_i\ge0,\ b\ge1).
\]
For every $J$ with the same integral closure as the displayed
product, put $L_E=bv_E(B)+\sum_i a_iv_E(I_i)$ on $W$.
For each nonempty intersection of components $E$ of positive order
meeting the fibre of $x$, indexed by $A$, one has
\[
                   \prod_{E\in A}(s+\nu_E/L_E)\mid b_{J,x}(s).
\]
The topological and compatible split arithmetic pole-order conclusions
of Section~\ref{tor} hold for every such $J$.
\end{theorem}
\begin{proof}
Take a simultaneous principalization by smooth blowups over $V(K)$.
An effective exceptional divisor $D$ on $W$ has
$\mathcal O_W(-D)$ relatively very ample and generated. Indeed at
each blowup tensor the new relatively ample negative exceptional
bundle with the pullback of a sufficiently high power of the previous
one, then take a sufficiently high final power. For the identity use
$D=0$. Set $B_0=\pi_*\mathcal O_W(-D)\subseteq\mathcal O_X$
and $B=B_0K^M$. Outside $V(K)$ the ideal $B_0$ is the unit ideal.
The two inclusions follow from equality of radicals and Noetherianity.

The sections of $B_0$ give a closed immersion over $X$.
The pulled-back $I_i$ are invertible and generated. Products of
these sections with $b$ copies of the embedding sections still give
a closed immersion by the Segre embedding. Their graph off $V(K)$
has closure $W$, which is exactly the ordinary blowup of the product.
This uses no surjectivity for multiplication of direct images.
The normalized blowup of every indicated $J$ is therefore $W$ with
the same normal crossings divisor. Group equal ratios in $A$.
Each group still meets and has a general stratum away from the
remaining components, arbitrarily near the fibre. Theorem~\ref{main}
at that stratum supplies the full group multiplicity. The assertion
on poles follows from the toroidal case.
\end{proof}
For one ideal and $M=1$ the sequence $I^aB$ lies between $I^{a+q}$
and $I^{a+1}$. Thus the difference of exponents is bounded. Limits
of rescaled roots of this sequence alone give no divisibility for $b_I$.

\section*{A question}
\begin{question}
For an arbitrary normalized blowup, can the leading residue of a topological pole of order $r$ at $-\rho$ be detected by a length-$r$ principal part in the original Bernstein quotient at $-\rho$?
\end{question}
A contracted critical stratum may meet lower-ratio divisors over every one of its image points. The local positivity argument then sees a different pole first, and the face induction needs a toroidal boundary.

\end{document}